\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=237mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-eighth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\D}{\mathbb D}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\arctanh}{\operatorname{arctanh}}

\hypersetup{pdftitle={CGI 58 — Unique Optimal Sampling Nodes and Weights for Integrating Bounded Analytic Functions Along a Disk Diameter}}
\title[CGI 58 --- Optimal quadrature on a diameter]{CGI 58 --- Unique Optimal Sampling Nodes and Weights\\
for Integrating Bounded Analytic Functions\\
Along a Disk Diameter}
\begin{document}
\begin{abstract}
We consider functions that are analytic and bounded in modulus by one
on the unit disk and real on its real diameter. For every \(n\), the
minimax rule for integration along this diameter has a unique set of
\(n\) real nodes and unique positive weights. With two samples, the rule
reduces the worst-case error by more than \(6.20\%\) relative to
two-point Gauss--Legendre quadrature. The integral of the squared
Blaschke product has exactly one stationary point among ordered
distinct nodes. We prove a weighted extension in hyperbolic coordinates
by continuation from orthogonal polynomials. A residue calculation
characterizes attainment of the error bound at prescribed nodes.
Every optimal deterministic adaptive algorithm uses the same nodes
on the zero input.
\end{abstract}
\maketitle

\section{The quadrature problem}

Let \(\D=\{z\in\C:|z|<1\}\). We consider the class \(\mathcal F\)
of analytic functions \(f\) on \(\D\) with
\(|f(z)|\le1\) and \(f((-1,1))\subset\R\).
For \(u_i\in(-1,1)\) and \(c_i\in\R\), put
\[
 e(u,c)=\sup_{f\in\mathcal F}
 \left|\int_{-1}^1 f(t)\dd t-\sum_{i=1}^n c_i f(u_i)\right|,
 \qquad E_n=\inf_{u,c}e(u,c).
\]
The endpoints carry no mass.

\subsection*{Two samples on a diameter}
The two-point Gauss--Legendre rule
\(G(f)=f(-1/\sqrt3)+f(1/\sqrt3)\) integrates every cubic exactly.
For the class \(\mathcal F\), moving both nodes toward zero and
reducing both weights gives a smaller worst-case error.
The optimal rule has the form
\[
 Q_*(f)=c\bigl(f(-u)+f(u)\bigr),\qquad
 u\simeq0.5479964079,\quad c\simeq0.9361983322 .
\]
To quantify the gain, consider
\[
 A(z)=\frac{3z^2-1}{3-z^2},\qquad
 F(z)=\frac{4A(z)^2-1}{4-A(z)^2}.
\]
The function \(A\) is a Blaschke product with the two Gauss nodes
as zeros. A disk automorphism applied to \(A^2\) gives \(F\in\mathcal F\).
Both Gauss samples equal \(-1/4\), so \(G(F)=-1/2\).
The integral of \(F\) is approximately \(-0.2028418294\).
Writing \(e_G\) for the worst-case error of \(G\), we obtain
\[
 e_G\ge\int_{-1}^1 F(t)\dd t-G(F)>0.297158170,\qquad
 E_2<0.278716309 .
\]
Thus \(1-E_2/e_G>6.20\%\). The single test function supplies a
lower bound on \(e_G\). Section~\ref{examples} certifies both
inequalities and the displayed node and weight.

\subsection*{The extremal problem}
Write
\begin{equation}\label{Bl}
 b_a(z)=\frac{z-a}{1-az},\qquad
 B_u(z)=\prod_{i=1}^n b_{u_i}(z),\qquad
 J(u)=\int_{-1}^1 B_u(t)^2\dd t .
\end{equation}
Since \(B_u^2\in\mathcal F\) vanishes at the nodes, every rule
satisfies \(e(u,c)\ge J(u)\).

Osipenko \cite[Theorem~3.1]{O} gives the optimal error formula
for bounded analytic functions on real subintervals of the disk.
For function values alone, this formula identifies the optimum with
the minimum of the integrated squared Blaschke product. On
\([-\sqrt{k},\sqrt{k}]\), Osipenko's Theorem~3.2 and Corollary~3.2
give uniqueness under the sufficient condition~(3.4) of \cite{O}.
That condition excludes the full diameter \(k=1\).
Boyanov \cite[pp.~1040--1041]{B} records Loeb's existence result
and lists uniqueness for the full diameter with unit weight as open.
Theorem~\ref{main} settles this case and gives uniqueness even
among the strictly ordered stationary configurations.

The corresponding product minimization on a strip has also been
used in numerical integration in weighted Hardy spaces
\cite{TOS,HT}. Under \(t=\tanh x\) the present integral has
weight \(\sech^2 x\), and the product in \eqref{Bl} becomes a
product of hyperbolic tangents. The issue is uniqueness in a
nonconvex minimization problem.

\begin{thm}\label{main}
For every integer \(n\ge1\), \(J\) has exactly one stationary point
in \(-1<u_1<\cdots<u_n<1\). This is the unique ordered minimizer,
and its Hessian is positive definite. There is exactly one optimal
ordered rule. Its weights are strictly positive, and
\[
 E_n=J(u),\qquad u_i=-u_{n+1-i},\qquad c_i=c_{n+1-i}.
\]
The same error \(E_n\) is optimal among deterministic algorithms
using at most \(n\) real point values. Every optimal algorithm
samples precisely this node set when all observations are zero.
\end{thm}

Even for a single node, equality in \(e(u,c)\ge J(u)\)
requires a condition on the node. At \(u=4/5\) the admissible
function \(-b_u\) gives
\begin{equation}\label{gap}
 e(u,c)-J(u)\ \ge\int_{-1}^1(-b_u-b_u^2)\dd t
 =-\frac74+\frac{27}{32}\log9>\frac5{64}.
\end{equation}
The identity follows by the substitution \(z=1-ut\).
For the strict inequality use
\(\log9=4\arctanh(1/2)>13/6\).
We prove attainment at stationary nodes in Section~\ref{rule}.
Thus the minimum formula does not require an equality for each
prescribed node set.

\section{A weighted product problem}\label{weight}

On a finite interval \(I=[a,b]\), \(a<b\), or on \(I=\R\),
let \(w=\ee^{-V}\) for a convex \(C^1\) function \(V\).
Assume \(w\) is integrable on \(\R\) in the latter case and
positive and continuous up to both endpoints in the former.
For \(\lambda\ge0\) define
\[
 h_\lambda(r)=
 \begin{cases}
 (2/\lambda)\tanh(\lambda r/2),&\lambda>0,\\
 r,&\lambda=0 .
 \end{cases}
\]
We use \(\lambda>0\) on \(\R\). Put
\begin{equation}\label{I}
 P(x,y)=\prod_{i=1}^n h_\lambda(x-y_i)^2,\qquad
 \mathcal I_\lambda(y)=\int_I w(x)P(x,y)\dd x .
\end{equation}
Let \(\Omega_I\) denote the open set of strictly increasing
\(n\)-tuples in the interior of \(I\).

\begin{thm}\label{weighted}
For the indicated intervals, weights and parameters,
\(\mathcal I_\lambda\) has exactly one stationary point in
\(\Omega_I\). It is the unique ordered global minimum.
At this point the Hessian is positive definite with positive row
sums and nonpositive off-diagonal entries. The off-diagonal
entries are strictly negative when \(\lambda>0\).
\end{thm}

Taking \(I=\R,\ \lambda=2,\ w(x)=\sech^2 x\), and
\(u_i=\tanh y_i\) gives \(J(u)=\mathcal I_2(y)\).
Here \(V(x)=2\log\cosh x\) is convex.
At a stationary point the coordinate change transforms the Hessian
by invertible congruence. Theorem~\ref{weighted} therefore proves
the part of Theorem~\ref{main} concerning \(J\).

\subsection*{The Hessian at a stationary point}

Away from the nodes write
\[
 \psi_i(x)=\partial_{y_i}\log P(x,y)=
 \begin{cases}
 -2\lambda/\sinh(\lambda(x-y_i)),&\lambda>0,\\
 -2/(x-y_i),&\lambda=0 .
 \end{cases}
\]
All integrands below are interpreted after multiplication by
\(P\), so the apparent poles are removable. One can differentiate
the original product under the integral. On the line the kernel
and its derivatives of each fixed order are bounded. At a
stationary point with distinct nodes the Hessian \(H\) satisfies
\begin{equation}\label{critical}
 \int_I wP\psi_i\dd x=0,\qquad
 H_{ij}=\int_I wP\psi_i\psi_j\dd x\quad(i\ne j).
\end{equation}

Fix \(i<j\) and \(\lambda>0\). Write
\(s=\lambda(x-y_i),\ t=\lambda(x-y_j)\). Then
\(s-t=\lambda(y_j-y_i)>0\) is constant. The identities
\[
 \frac1{\sinh s\sinh t}
  =\frac{\coth t-\coth s}{\sinh(s-t)},\qquad
 \coth s=\frac1{\sinh s}+\tanh(s/2)
\]
reduce the mixed integral in \eqref{critical} to
\[
 H_{ij}=\frac{4\lambda^2}{\sinh(s-t)}
 \int_I wP\bigl(\tanh(t/2)-\tanh(s/2)\bigr)\dd x<0.
\]
Both reciprocal hyperbolic sines integrated to zero by stationarity.
For \(\lambda=0\), partial fractions in
\(1/[(x-y_i)(x-y_j)]\) give \(H_{ij}=0\).

Write \(R_i=\sum_jH_{ij}\). Translation of every node differentiates
the factor \(P\psi_i\) as \(-\partial_x(P\psi_i)\). Integrating
by parts and using \eqref{critical} gives
\begin{equation}\label{row}
 R_i=(wP\psi_i)(a)-(wP\psi_i)(b)
  -\int_I wP\psi_i(x)\bigl[V'(x)-V'(y_i)\bigr]\dd x.
\end{equation}
The two boundary contributions are positive on a finite interval.
The signed integrand, with the leading minus sign, is nonnegative
because \(V'\) is nondecreasing and \(\psi_i\) has sign \(y_i-x\).
On the line the boundary terms vanish. Indeed an integrable
positive log-concave weight decreases to zero along both tails
away from a maximum and \(\int_\R |w'|<\infty\). Hence one may
integrate by parts on finite intervals and pass to the limit.
In this case \(V'\) cannot be constant, so the integral gives a
strictly positive contribution to every row.

It follows that \(R_i>0\) and for \(v\in\R^n\)
\begin{equation}\label{H}
 v^THv=\sum_i R_i v_i^2+\sum_{i<j}(-H_{ij})(v_i-v_j)^2 .
\end{equation}
In particular \(H\) is positive definite. Also \(H^{-1}\) has
nonnegative entries. If \(Hz\ge0\) and \(z_i\) is a negative
minimum component, then \((Hz)_i\le R_i z_i<0\), a contradiction.

\section{Continuation and the boundary}\label{cont}

\subsection*{Coincident nodes}
Suppose two nodes coincide at \(y_0\). Separate them to
\(y_0-\eps\) and \(y_0+\eps\). For \(\lambda>0\) set
\(r=\tanh(\lambda(x-y_0)/2)\) and
\(z=\tanh^2(\lambda\eps/2)\).
Apart from the positive factor \((2/\lambda)^4\), their product is
\[
 \left(\frac{r^2-z}{1-r^2z}\right)^2 .
\]
Its derivative with respect to \(z\) at zero is
\(-2r^2(1-r^4)\), strictly negative except at \(x=y_0\).
Since \(z''(0)=\lambda^2/2\) as a function of \(\eps\), the
splitting direction has strictly negative second derivative
after integration, even in a larger group of coincident nodes.
For \(\lambda=0\) the same conclusion follows from
\(\bigl((x-y_0)^2-\eps^2\bigr)^2\).
Thus coincident interior nodes cannot minimize the product.

\begin{proof}[Proof of Theorem~\ref{weighted}]
First let \(I=[a,b]\) and vary \(\lambda\) in \([0,\Lambda]\).
The product and its first two node derivatives are continuous
jointly in the parameters, including at \(\lambda=0\) and at
coincidences. At a node equal to \(a\) the corresponding first
derivative is strictly negative, and at \(b\) it is strictly
positive. These facts follow from the sign of \(P\psi_i\)
off the finite node set. The objective is symmetric in the nodes,
so an inward perturbation can always be reordered.
A global minimum on the closed ordered region is therefore
interior with distinct nodes.

The stationary pairs \((\lambda,y)\) with \(y\in\Omega_I\) form
a compact set. A limit cannot meet an endpoint by the first
derivative test just given. At a collision the limit Hessian
would be positive semidefinite by \eqref{H}, contradicting the
negative splitting direction.
The implicit function theorem continues each stationary point
locally and uniquely in \(\lambda\). At zero the formula for
\(h_\lambda\) has a smooth even extension in the parameter.
Each fiber is compact and discrete, hence finite. An extra branch
arbitrarily near a fixed parameter would have a convergent
subsequence violating local uniqueness. The number of stationary
points is therefore constant.

At \(\lambda=0\), write \(Q(x)=\prod_i(x-y_i)\). The critical
equations are
\[
 \int_a^b w(x)Q(x)\frac{Q(x)}{x-y_i}\dd x=0,\qquad 1\le i\le n.
\]
Evaluation at the nodes shows that the polynomials
\(Q(x)/(x-y_i)\) form a basis of the polynomials of degree
less than \(n\). Thus \(Q\) must be the unique monic orthogonal
polynomial of degree \(n\). It has \(n\) simple zeros inside
\((a,b)\), since otherwise the product of the linear factors at
its interior sign changes contradicts orthogonality.
Hence the constant number of stationary points is one.

Now take \(I=\R,\ \lambda>0\). Compactify each node coordinate
by adjoining \(\pm\infty\). The integral extends continuously by
dominated convergence, with each infinite node contributing
the constant factor \((2/\lambda)^2\). Moving that node to a
finite location strictly decreases the integral. A minimum
exists at finite nodes, and splitting excludes coincidences.

Finally, two distinct stationary points in \(\Omega_\R\) would
give two strict local minima by \eqref{H}. Take disjoint small
closed balls inside the ordered region, each with its center
value strictly below every boundary value. Truncating the integral
to \([-R,R]\) changes it uniformly by at most
\((2/\lambda)^{2n}\int_{|x|>R}w(x)\dd x\).
For large \(R\) both balls would contain interior stationary
points of the truncated problem. The finite interval result
excludes this.
\end{proof}

\section{Attainment and uniqueness of the weights}\label{rule}

The argument in this section also applies with \(\dd t\) replaced
by a finite positive Borel measure \(\dd\mu(t)\) on \((-1,1)\)
whose support contains an interval of positive length. Write
\(e_\mu,J_\mu\) for the corresponding quantities.

\begin{prop}\label{attain}
For distinct fixed nodes \(u_i\) there exists a real vector \(c\)
such that \(e_\mu(u,c)=J_\mu(u)\) if and only if
\(\nabla J_\mu(u)=0\). When it exists, the vector is unique and
each entry is positive.
\end{prop}
\begin{proof}
For necessity, keep one copy of \(B_u\) fixed and replace the other
by \(B_{u+\eps e_i}\), where \(e_i\) is a coordinate vector.
The product belongs to \(\mathcal F\) for small real \(\eps\)
and vanishes at every original node. Its integral has a maximum
at zero if the lower bound is attained, so
\(\tfrac12\partial_i J_\mu(u)=0\).

Conversely fix stationary nodes and write \(B=B_u\). Put
\[
 K(z,t)=\frac{1-t^2}{(z-t)(1-tz)} .
\]
Since \(\partial_a b_a(t)=b_a(t)K(a,t)\), stationarity reads
\begin{equation}\label{stat}
 \int B(t)^2 K(u_i,t)\dd\mu(t)=0 .
\end{equation}
The products have removable singularities at the nodes. First
take \(f\in\mathcal F\) analytic on a neighborhood of the closed
disk and define
\[
 R(t)=\frac{B(t)^2}{2\pi\ii}
 \oint_{|z|=1}\frac{f(z)}{B(z)^2}K(z,t)\dd z .
\]
For \(z=\ee^{\ii\theta}\), \(|B(z)|=1\) and
\(K(z,t)\dd z/\ii=(1-t^2)|z-t|^{-2}\dd\theta\).
The Poisson kernel has mean one, so \(|R(t)|\le B(t)^2\).

For \(t\) off the nodes the pole at \(z=t\) gives \(f(t)\).
The double poles of the remaining kernel give
\begin{align*}
 R(t)=f(t)+\sum_i\frac{B(t)^2}{B'(u_i)^2}
 \biggl[& f(u_i)\partial_zK(u_i,t)\\
 &+\left(f'(u_i)-\frac{B''(u_i)}{B'(u_i)}f(u_i)\right)K(u_i,t)
 \biggr].
\end{align*}
Indeed the Laurent expansion of \(1/B(z)^2\) at \(u_i\) begins
with \(B'(u_i)^{-2}[(z-u_i)^{-2}
 -(B''(u_i)/B'(u_i))(z-u_i)^{-1}]\).
All products in the formula extend continuously in \(t\) across
the nodes. Integrate and apply \eqref{stat}. The derivative data
cancel, giving
\begin{align}
 \int R\dd\mu&=\int f\dd\mu-\sum_i c_i f(u_i),\notag\\
 c_i&=-\frac1{B'(u_i)^2}\int B(t)^2\partial_zK(u_i,t)\dd\mu(t).
 \label{weights}
\end{align}
Here
\[
 -\partial_zK(u_i,t)=
 \frac{(1-t^2)(1-2tu_i+t^2)}{(u_i-t)^2(1-tu_i)^2}>0
\]
away from \(u_i\), so \(c_i>0\). This proves the upper bound
\(J_\mu(u)\). Applying it to \(f(rz)\) and letting \(r\uparrow1\)
proves it on the entire class.

To prove uniqueness, any attaining weights must give a maximum
of the signed error at \(\eps=0\) for the admissible functions
\[
 f_\eps(t)=
 \frac{b_{u_i}(t)^2+\eps}{1+\eps b_{u_i}(t)^2}
 \prod_{j\ne i}b_{u_j}(t)^2,\qquad -1<\eps<1 .
\]
The first factor is a disk automorphism applied to \(b_{u_i}^2\).
Differentiation at zero forces
\begin{equation}\label{weight2}
 c_i=\frac{\displaystyle\int (1-b_{u_i}(t)^4)
                   \prod_{j\ne i}b_{u_j}(t)^2\dd\mu(t)}
              {\displaystyle\prod_{j\ne i}b_{u_j}(u_i)^2}.
\end{equation}
This determines every coefficient uniquely.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
By Theorem~\ref{weighted}, \(J\) has one ordered minimum at
distinct nodes. Proposition~\ref{attain} gives the unique attaining
weights there. Any other attaining rule would have to minimize
\(J\) too. Reflection of a rule preserves its error and hence
gives the stated symmetries.

Consider a deterministic algorithm and follow its observations
on the zero function. Let \(v\) be the list of its distinct nodes
on this path, with \(m\le n\) entries. Both \(B_v^2\) and
\(-B_v^2\) give the same observations and output, so at least
one has error at least \(\int B_v^2\dd t\). An empty list gives
the product one. If \(m<n\), adding distinct nodes strictly decreases
the integral, since each additional squared factor is strictly
below one inside the diameter. If \(m=n\), the integral is at least
\(E_n\), with equality only at the minimizing node set.
This proves the claim on the zero-input path.
\end{proof}

\subsection*{A positive analytic weight with two minimizers}

Take \(\dd\mu(t)=(t^2+1/10)\dd t\) and \(n=1\).
The objective as a function of \(y=\arctanh u\) is even and
its second derivative at zero is
\[
 2\int_{-1}^1(1-t^2)(1-3t^2)(t^2+1/10)\dd t=-\frac8{175}.
\]
Zero is a strict local maximum. The limit at either infinite end
is the total mass, strictly larger than any finite value.
Thus there are at least two distinct minimizing nodes, each
giving an optimal rule by Proposition~\ref{attain}.
Positivity and analyticity of the density alone do not imply
uniqueness.

\section{Moving the weight and computing the nodes}

\begin{cor}\label{compare}
Let \(w_0,w_1\) satisfy Theorem~\ref{weighted} on the same
interval with the same \(\lambda\). If \(\ell=\log(w_1/w_0)\)
is nondecreasing and nonconstant, each minimizing node increases
strictly as the weight varies through
\(w_\theta=w_0^{1-\theta}w_1^\theta,\ 0\le\theta\le1\).
\end{cor}
\begin{proof}
Log-concavity is preserved and \(w_\theta\le w_0+w_1\).
The unique minimizer is continuous in \(\theta\) by compactness
and dominated convergence, using the compactification from
Section~\ref{cont} on the line. At an interior parameter the
implicit function theorem applies. Indeed for small \(\eta>0\)
the product \(w_\theta|\ell|\) is bounded by a constant times
\(w_{\theta-\eta}+w_{\theta+\eta}\).
At stationarity the \(i\)th component of the partial derivative
of the gradient with respect to \(\theta\) is
\[
 \int_I w_\theta P\psi_i(x)(\ell(x)-\ell(y_i))\dd x<0.
\]
The sign is strict because \(\ell\) is continuous and nonconstant.
The derivative of the node vector is the negative of the inverse
Hessian applied to this column. The nonnegative inverse has
strictly positive diagonal, so each derivative is positive.
\end{proof}

On the line discard the constant factor in \eqref{I} and set
\[
 F_n(y)=\int_\R w(x)\prod_{i=1}^n\tanh^2(\lambda(x-y_i)/2)\dd x,
 \qquad m_n=\min F_n,\qquad m_0=\int_\R w(x)\dd x.
\]
\begin{prop}\label{descent}
Let \(L=n\lambda^2m_0\). From any strictly increasing starting
vector with \(F_n(y^0)<m_{n-1}\), the iteration
\[
 y^{k+1}=y^k-\frac1{2L}\nabla F_n(y^k)
\]
preserves strict order and converges to the unique ordered
minimum. One admissible start is obtained by adding a new,
distinct node to an optimal \((n-1)\)-tuple and sorting.
\end{prop}
\begin{proof}
A single factor and its first two node derivatives have absolute
values at most \(1,\lambda,\lambda^2\). Thus
\(\|\nabla^2 F_n\|\le L\). Taylor's inequality gives a decrease
of at least \(\|\nabla F_n\|^2/(4L)\) at each step, and the gradients
tend to zero. The initial sublevel set is bounded. Otherwise a
limit on the compactification would have at most \(n-1\) finite
nodes and a value at least \(m_{n-1}\).

To exclude collisions let \(e=(e_i-e_j)/\sqrt2\), let \(z\)
replace the two coordinates by their mean, and put
\(s=(y_i-y_j)/\sqrt2\). Symmetry at \(z\) gives
\[
 \partial_i F_n(y)-\partial_j F_n(y)=a_{ij}(y)(y_i-y_j),
 \qquad a_{ij}(y)=\int_0^1 e^T\nabla^2 F_n(z+tse)e\dd t .
\]
Every difference is multiplied by
\(1-a_{ij}(y)/(2L)\ge1/2\). Moreover \(a_{ij}<0\) at a
coincidence by the splitting calculation. Compactness and
continuity give a uniform \(\delta>0\) such that gaps below
\(\delta\) increase. Every gap therefore stays at least the
smaller of its initial value and \(\delta/2\).
All cluster points are strictly ordered stationary points, hence
the whole sequence converges. An additional finite factor
strictly lowers the value, proving the starting assertion.
\end{proof}
The iteration uses exact integrals. Its convergence statement
places no bound on the number of evaluations at a specified
precision.

\section{The first rules}\label{examples}

At \(n=1\) the node is zero. Equation~\eqref{weight2} gives the
weight \(\int_{-1}^1(1-t^4)\dd t=8/5\), and \(E_1=2/3\).
The table gives the rightmost node, its weight and the error.
The accompanying rational calculation certifies more digits than
displayed here. It is independent of the proof for all \(n\).

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
 \(n\) & \(u_n\) & \(c_n\) & \(E_n\) \\
\midrule
1 & 0.0000000000 & 1.6000000000 & 0.666666666667 \\
2 & 0.5479964079 & 0.9361983322 & 0.278716308725 \\
3 & 0.7893560966 & 0.4863167360 & 0.132259506357 \\
4 & 0.8969375598 & 0.2499405261 & 0.068139447390 \\
5 & 0.9469626221 & 0.1316770738 & 0.037239486071 \\
6 & 0.9714279723 & 0.0717722696 & 0.021291548872 \\
7 & 0.9839850665 & 0.0404752596 & 0.012619699998 \\
8 & 0.9907131704 & 0.0235485922 & 0.007704770392 \\
9 & 0.9944552685 & 0.0140857534 & 0.004822922684 \\
10 & 0.9966049136 & 0.0086340208 & 0.003084325407 \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Certifying the Gauss comparison}
For the function \(F\) in Section~1, direct simplification gives
\[
 F(t)+\tfrac14
   =\frac{15}{140}\frac{(3t^2-1)^2}{1-r(t)},\qquad
 r(t)=\frac{18t^2+5t^4}{35},\qquad 0\le r(t)\le\frac{23}{35}.
\]
Replace \(1/(1-r)\) by \(\sum_{j=0}^{119}r^j\) and integrate each
monomial using \(\int_{-1}^1 t^{2m}\dd t=2/(2m+1)\).
The integrated remainder is positive and bounded above by
\[
 8\cdot\frac{15}{140}\frac{(23/35)^{120}}{1-23/35}.
\]
Rational arithmetic then gives
\[
 0.2971581705881877
 <\int_{-1}^1 F(t)\dd t-G(F)
 <0.2971581705881878 .
\]
Together with the enclosure of \(E_2\) below, this proves the
percentage bound for the two worst-case errors. For individual
functions the ordering can reverse. For example, \(G(1)=2\) and
\(Q_*(1)=2c<2\).

\subsection*{An independent two-node check}
For nodes \(\pm u\), put \(a=u^2\) and
\(D(a)=\int_{-1}^1[(t^2-a)/(1-at^2)]^2\dd t\).
The derivative is
\[
 D'(a)=-4\sum_{k\ge0}\binom{k+2}{2}a^k
 \left[\frac1{2k+3}-\frac1{2k+7}
 -a\left(\frac1{2k+1}-\frac1{2k+5}\right)\right].
\]
This follows by expanding \((1-at^2)^{-3}\) after differentiation.
For \(a<1/3\) the tail starting at \(M=96\) is bounded in
absolute value by \(8\binom{M+2}{2}a^M\), since the ratio of
successive binomial majorants is less than \(1/2\).
With \(u_-=0.547996407902220771668312564206\) and
\(u_+=u_-+10^{-30}\), rational evaluation gives
\(D'(u_-^2)<-10^{-32}\) and \(D'(u_+^2)>10^{-32}\).
Symmetry makes a critical point on this curve stationary in
both nodes, so these endpoints enclose the positive optimal node.

\subsection*{Enclosing a stationary point}
For completeness we detail the validation of the table.
The file \texttt{anc/centers.txt} supplies rational trial nodes
\(u_i=U_i/S\), where \(S=10^{88}\).
The verification uses \(y_i=\arctanh u_i\) implicitly.
Set \(h=\arctanh(1/33)=\tfrac12\log(17/16)\), so that
\(1/34<h<1/32\). We approximate the integral, its first and
second derivatives in \(y\), and the numerators of \eqref{weight2},
all divided by \(h\). At a grid point \(x=kh\) put
\(t=\tanh x\) and \(q_i=\tanh(x-y_i)\). The integrands have the
common factor \(1-t^2\). A node contributes \(q_i^2\), replaced
for one or two derivatives by
\[
 -2q_i(1-q_i^2),\qquad 2(1-q_i^2)(1-3q_i^2)
\]
respectively. For a weight numerator the replacement is \(1-q_i^4\).

On \(\operatorname{Im}x=\pm\pi/4\) we have \(|q_i|=1\) and
\(|\sech^2 x|=2/\cosh(2\operatorname{Re}x)\).
The remaining product is bounded by 16, so the integral of the
modulus along either line is at most \(16\pi\).
The infinite trapezoidal error in these units is bounded by
\[
 \frac{32\pi}{h(\exp(\pi^2/(2h))-1)}
 \le\frac{32\cdot4\cdot34}{(27/10)^{144}-1}.
\]
Indeed the periodization of an integrand \(G\) with period \(h\)
has Fourier coefficients
\(h^{-1}\int_\R G(x)\ee^{-2\pi\ii jx/h}\dd x\).
Shifting to the lower line for \(j>0\) and the upper one
for \(j<0\) bounds each nonconstant coefficient by
\(16\pi\ee^{-\pi^2|j|/(2h)}/h\).
Exponential decay justifies periodization and the shifts.
Summing gives the stated estimate, as in \cite{TW}.

Keep \(|k|\le2800\). The real tails cost at most
\(128\cdot17(16/17)^{2801}\) by
\(\sech^2 x\le4\ee^{-2|x|}\).
For \(k\ge0\), round
\(t=(17^k-16^k)/(17^k+16^k)\) down to a multiple of \(1/S\)
and reflect for negative \(k\). Round each \(b_{u_i}(t)\)
down on the same grid. Since \(|u_i|\le0.9999\),
\(|b'_{u_i}|\le20000\) on the real interval. Thus each argument
changes by at most \(20001/S\). Treating \(t,q_i\) as separate
variables, the displayed factors give an absolute first partial
derivative bound of 128 for each full integrand on the real cube.
The arithmetic error is at most \(5601\cdot15\cdot128\cdot20001/S\).
The three bounds sum to less than \(10^{-55}\). All products
after rounding are evaluated exactly.

Write \(G_0\) for an upper bound on the gradient norm of
\(\mathcal I_2/h\) at the trial center and \(D_0\) for a lower
bound on \(\min_i(H_{ii}-\sum_{j\ne i}|H_{ij}|)\), where
\(H\) here denotes the Hessian of \(\mathcal I_2/h\) at that center.
Both bounds include the errors above.
On the ball of radius \(\rho=10^{-35}\) the least Hessian
eigenvalue is at least
\[
 \ell=D_0-64\cdot34\,n^2\rho .
\]
Indeed the first three node derivatives of a factor have bounds
\(2,4,16\), so every third partial of \(\mathcal I_2\) is
bounded by 64 after integration. Use the row norm bound on the
change in the Hessian.
For \(1\le n\le10\) the script checks
\(\ell>10^{-8},\ G_0<\rho\ell/2\) and disjoint node intervals.
Taylor's inequality places a minimum in the open ball, hence
the unique stationary point lies there.

The \(u_i\) change by at most \(\rho\). Convexity inside the ball
bounds the change of the objective divided by \(h\) by \(\rho G_0\).
The numerator and denominator in \eqref{weight2} change by at most
\(8n\rho\) and \(4n\rho\), respectively, by differentiating their
factors in hyperbolic coordinates. For rescaling the integrals,
the first 28 terms of the series for \(h\) have error at most
\(2/33^{57}<10^{-85}\). The program checks positive lower
denominators and identical rounding at both ends of every interval.

\subsection*{Reproducibility}
Run \texttt{python3 anc/run.py} from the extracted source directory
with SymPy installed. The programs reproduce the ten rules,
check the two-node derivative signs and the Gauss comparison,
and reject a deliberately perturbed trial center.
The files \texttt{anc/certificate.txt} and \texttt{anc/verification.txt}
contain the numerical certificate and the run log.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He requested the opening comparison with two-point Gauss–Legendre quadrature and the discussion of Osipenko's 1989 results.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, literature comparison, verification programs and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}